\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,booktabs}
\usepackage[letterpaper,hmargin=0.98in,top=0.92in,bottom=0.89in,
            headheight=14pt,headsep=18pt]{geometry}
\usepackage{xcolor}
\definecolor{linkink}{HTML}{214F69}
\usepackage[colorlinks,allcolors=linkink,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={The universal asymptotic rank exponent in every order},pdfauthor={Yilin Liu},pdflang=en}

\makeatletter
\def\ps@paper{%
  \def\@oddhead{\small\color{black!75}\itshape The universal asymptotic rank exponent in every order\hfil\normalfont\small\thepage}%
  \let\@evenhead\@oddhead
  \let\@oddfoot\@empty\let\@evenfoot\@empty
  \let\sectionmark\@gobble}
\renewcommand{\@maketitle}{%
  \begingroup\centering
    \vspace*{.8em}%
    {\fontsize{20}{24}\selectfont\@title\par}%
    \vskip 1em{\large\@author\par}%
    \vskip .32em{\small\@date\par}%
    \vskip 1.55em
  \endgroup}
\renewenvironment{abstract}
  {\small\leftskip=1.8em\rightskip=1.8em\parindent=1em
   \noindent\textbf{Abstract.}\enspace}{\par}
\renewcommand\section{\@startsection{section}{1}{0pt}%
  {-3.1ex plus -.7ex minus -.4ex}{1.45ex plus .3ex}%
  {\normalfont\Large\bfseries\raggedright}}
\renewcommand\subsection{\@startsection{subsection}{2}{0pt}%
  {-2.8ex plus -.6ex minus -.3ex}{1ex plus .2ex}%
  {\normalfont\large\bfseries\raggedright}}
\renewcommand\paragraph{\@startsection{paragraph}{4}{0pt}%
  {2ex plus .5ex minus .3ex}{-.65em}{\normalfont\normalsize\bfseries}}
\makeatother
\AtBeginDocument{%
  \setlength{\abovedisplayskip}{8.5pt plus 2pt minus 3pt}%
  \setlength{\belowdisplayskip}{8.5pt plus 2pt minus 3pt}%
  \setlength{\abovedisplayshortskip}{3pt plus 2pt}%
  \setlength{\belowdisplayshortskip}{5pt plus 2pt minus 2pt}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\cat}{\operatorname{CAT}(0)}
\newcommand{\K}{\mathbb{K}}
\newcommand{\rk}{\widetilde R}
\newcommand{\med}{\mathcal M}
\allowdisplaybreaks[1]
\title{The universal asymptotic rank exponent in every order}
\author{Yilin Liu}

\date{22 December 2026}
\begin{document}
\maketitle\thispagestyle{empty}
\begin{abstract}
For tensors over an arbitrary field, we determine the universal asymptotic rank exponent in
every order. In odd order \(2m+1\) it equals \(m^2/\sqrt{m^2-1/4}\), matching Zhou's lower
bound. We also characterize the formats that attain this value. A list of positive integer
dimension exponents summing to \(2m+1\) is extremal if and only if it admits a partition
into three groups of weights \(m,m,1\). Every other such format has exponent at most \(m+1/(8m)\).

We study weighted geometric medians at unit spectral price. In odd order, summing
first-variation inequalities forces a site of multiplicity \(m\) in every extremal
configuration above a suitable threshold. A transposition argument in complete \(\cat\)
cones then lets us compare many triangles in a single Euclidean configuration. For all odd
orders from nine onward, we use triangles sharing an edge and an inequality obtained by
deleting one entry.
\end{abstract}

\section{Introduction}
How fast can the asymptotic rank of a tensor grow with its local dimensions? Grouping
factors can lower the rank. We determine the largest possible exponent in every order and
identify exactly which groupings preserve it in odd order.

Let \(R_\K(T)\) be the rank of a tensor \(T\) over a field \(\K\). For a format
\(a=(a_1,\ldots,a_d)\) of positive dimension exponents, define
\[
 \rk_\K(T)=\lim_{h\to\infty}R_\K(T^{\boxtimes h})^{1/h},
 \qquad
 \sigma_\K(a)=\sup_{n,T}\log_n\rk_\K(T).
\]
The power groups corresponding factors across the \(h\) copies. The supremum runs over
integers \(n\ge2\) and nonzero tensors \(T\) over \(\K\) whose \(i\)th factor has dimension
at most \(\lfloor n^{a_i}\rfloor\). We write \(\sigma_k(\K)=\sigma_\K(1^k)\), with
superscripts in lists denoting repetition.

\begin{theorem}[Universal exponent]\label{thm}
For every field \(\K\) and integer \(m\ge1\),
\[
\sigma_1(\K)=0,\qquad \sigma_{2m}(\K)=m,\qquad
 \sigma_{2m+1}(\K)=\beta_m:=\frac{m^2}{\sqrt{m^2-1/4}} .
\]
\end{theorem}
The upper bounds hold at every base \(n\). The worst exponent at base \(n\) converges to
the supremum as \(n\to\infty\). Indeed, take a tensor arbitrarily close to the supremum,
form the largest power that fits at base \(n\) and pad to the prescribed dimensions.

\begin{theorem}[Extremal formats]\label{format}
Let \(a=(a_1,\ldots,a_d)\) be a list of positive integers with sum \(2m+1\), where
\(m\ge1\) and \(d\ge2\). If the indices can be partitioned into three groups of weights
\(m,m,1\), then \(\sigma_\K(a)=\beta_m\). Otherwise
\[
 \sigma_\K(a)\le m+\frac1{8m}<\beta_m .
\]
\end{theorem}
For instance, when \(m\ge5\), the format \((m,m-1,1,1)\) attains \(\beta_m\), whereas
\((m,m-3,2,2)\) satisfies the strict bound. The difference between the bounds is of order \(m^{-3}\).

\paragraph{Prior work.}
Zhou~\cite[Section 5]{zhou} proved the even-order formula and the odd-order lower bound. In
odd order, Zhou~\cite{zhou} and Liu~\cite{liu} gave the upper bound \(m+O(m^{-1/3})\).
Tomar~\cite[Section 7]{tomar} sharpened the estimate to \(m+\Theta(m^{-1})\).
The rectangular theorem of Alman, Conner, Micha{\l}ek and Vassilevska
Williams~\cite[Theorem 1.2]{ac} gives the first equality in
\begin{equation}\label{split}
 \beta_m=\sigma_\K(m,m,1)\le\sigma_\K(m,1^{m+1})\le\sigma_{2m+1}(\K).
\end{equation}
Indeed, \(\beta_m\) is the diameter of the circumcircle of the acute triangle with sides
\(m,m,1\). Splitting a factor cannot decrease rank in any power, since regrouping preserves
simple tensors. We prove equality throughout~\eqref{split}.

\paragraph{Outline of the proof.}
The spectral formula in Section~\ref{inputs} expresses the exponent as a supremum of the
ratio of a weighted median cost to a spectral price. The main step is to find a site of
weight \(m\) in any extremal configuration above a suitable threshold. In
Section~\ref{extremal} we move all copies of a site together. First variation separates
distinct sites, and summing the resulting inequalities forces the desired multiplicity.

For three sites this determines the partition. To rule out more sites, we need Euclidean
comparisons that agree on overlapping triangles. Section~\ref{four} obtains them by
interchanging the roles of vectors and tests. Appendix~\ref{blocks} shows how to assemble
such comparisons from the blocks of a bipartite graph.

A single argument handles four sites in orders five and seven (Section~\ref{five}).
Triangles sharing an edge yield the strict bound in Theorem~\ref{format} without any
polynomial calculations (Section~\ref{star}). Sections~\ref{large} and~\ref{orderseven}
settle the remaining cases. Appendices~\ref{small}--\ref{sevenapp} give the arithmetic
details. The ancillary scripts reproduce the finite checks in exact arithmetic.

\section{Spectral and metric inputs}\label{inputs}
We begin over an algebraic closure and use Zhou's complete geodesic spectral
spaces~\cite[Section 3]{zhou}, whose metrics are \(\cat\) and whose logarithmic evaluations
are jointly convex. For background, see~\cite[Part II]{bh}.

\paragraph{Prices and medians.}
For a finite nonempty list \(X=(x_i)\), the \emph{price} \(\delta(X)\) is the base-two
logarithm of the spectral value of the binary diagonal \(\sum_{j=1}^2 e_j^{\otimes |X|}\)
with its factors at the sites \(x_i\). The price is monotone, ignores repetitions and
equals \(d(x_1,x_2)\) on a pair. We use
\begin{align}
 \sigma_\K(a)&=\sup_{\delta(X)>0}\frac{\med_a(X)}{\delta(X)},
 &\med_a(X)&=\min_z\sum_i a_i d(x_i,z),\label{cap}\\
 \sum_{i<j} b_i b_j d(x_i,x_j)&\le\tfrac14\Big(\sum_i b_i\Big)^2\delta(X)
 &&(b_i\ge0).\label{wire}
\end{align}
In~\eqref{cap}, \(a\) is a list of \(d\ge2\) positive integers and \(X\) ranges over lists
in all complete geodesic spectral spaces. Dividing the logarithmic evaluations by
\(\delta(X)\) gives a spectral point. Conversely, every spectral point admits such an
extension. Thus~\eqref{cap} follows from spectral duality and the format
formula~\cite[Theorem 3.23]{zhou},~\cite[Lemma 3.5]{am}. Dyadic padding costs less than one
bit before division by the power.

Equation~\eqref{wire} is Zhou's weighted wire inequality~\cite[Lemma 3.2]{zhou}. For \(k\)
unit weights, averaging the cost over the \(k\) possible centers \(x_i\) gives
\(\med_{1^k}\le k\delta/2\). A balanced flattening attains this bound in even order.

For a triple \(a\) of positive weights satisfying the triangle inequalities, let \(D(a)\)
be the diameter of the smallest disk enclosing a triangle with sides \(a_i\). We use
\(\med_a(X)\le D(a)\delta(X)\). For integer weights this follows from~\cite[Theorem
1.2]{ac}. Clearing denominators gives the rational case, and approximation from above gives
the real case by continuity.

Adjoining a point of the closed convex hull leaves the price unchanged. This follows from
convexity and continuity, starting with repeated sites. For \(x,x'\in X\), intersecting
submodularity and the triangle price bound~\cite[Lemmas 3.7 and 3.9]{zhou} give
\begin{equation}\label{insertion}
 \delta(X\cup\{y\})-\delta(X)\le
 \tfrac12\big(d(x,y)+d(x',y)-d(x,x')\big).
\end{equation}
By first variation, the logarithm map at a median preserves the radii and the minimum cost
as it takes the list into the complete tangent cone. Tangent prices are homogeneous. Joint
convexity ensures that this passage can only decrease the price~\cite[Lemma 5.2]{am}.

\paragraph{Descent to the ground field.}
Let \(T\) have \(k\) factors over \(\K\). A length-\(r\) decomposition of
\(T^{\boxtimes h}\) over \(\overline{\K}\) is defined over a finite extension of some
degree \(d\). Hence
\(R_\K(T^{\boxtimes hs})\le d^{k-1}r^s\).
Indeed, expand the first \(k-1\) factors in a field basis and apply a \(\K\)-linear
retraction fixing \(1\) to the last. Take \(hs\)th roots, let \(s\to\infty\) and then take
the infimum over \(h\). This proves that extension to \(\overline{\K}\) preserves the
asymptotic rank of \(T\).

Conversely, a tensor \(T\) over \(\overline{\K}\) is defined over a fixed finite extension
of degree \(d\). Expand \(T^{\boxtimes s}\) in a basis of this extension and stack its
\(d\) coefficient tensors along one factor. The resulting tensor over \(\K\) restricts to
\(T^{\boxtimes s}\) after scalar extension. If \(T\) has format \(a\) at base \(n\), the
stack fits the same format at base \(dn^s\), since \(a_i\ge1\). Thus
\(\rk_{\overline{\K}}(T)^s\le(dn^s)^{\sigma_\K(a)}\). Let \(s\to\infty\) to conclude.

\paragraph{Cone notation.}
In a metric cone with root \(o\), write \(|x|=d(o,x)\) and \([ru,sv]=rs\cos\angle(u,v)\)
for unit directions \(u,v\). This bracket is geodesically concave in each variable by the
squared-distance inequality and the exact quadratic identity for the squared norm. The
angular triangle inequality makes \(z\mapsto[y,z]\) \(|y|\)-Lipschitz. Nonopposite rays
span a flat sector. For a finite list \(y\) and weights \(b\ge0\), set
\[
 h_b(z)=\sum_i b_i[y_i,z],\quad
 F_y(b)=\operatorname*{arg\,max}_z(2h_b(z)-|z|^2),\quad L_y(b)=|F_y(b)|.
\]
Completeness, coercivity and strong concavity give a unique maximizer \(Y=F_y(b)\).
Optimizing along rays gives \(h_b(Y)=|Y|^2\) and \(L_y(b)=\max_{|z|\le1}h_b(z)\). By strong
concavity, \(2h_b(z)-|z|^2\le |Y|^2-d(Y,z)^2\). Equivalently, \(h_b(z)\le [Y,z]\).

\section{Stationarity and multiplicity}\label{extremal}
Fix an integer format \(a\) with at least two factors, positive entries and total weight
\(k=2m+1\), where \(m\ge2\). Write \(C=\sigma_\K(a)\). Represent each weight by that many
copies of its site. All copies at a given site move together. Throughout this section assume
\[
 C>B_m,\qquad B_2=\beta_2,\qquad B_m=m+1/(8m)\quad(m\ge3).
\]
\paragraph{An extremal configuration.}
Normalize a maximizing sequence in~\eqref{cap} to price one and take a pointed metric
ultralimit based at the first entry. The sites and medians stay bounded. Testing against
any bounded sequence of centers shows that the limit of the medians still minimizes the
cost. The ultralimit is complete and \(\cat\).

The spectral structure passes to the limit as in~\cite[Section 5 and Appendix A]{am}. The
transport inequality bounds the logarithmic evaluation of each fixed nonzero tensor on
bounded lists and makes its limit independent of the representatives. On noncollapsed
finite supports the limiting price lies between the diameter and a spanning-tree length, so
normalization preserves the spectral identities. On collapsed lists the logarithmic
evaluations of nonzero tensors vanish. For entries that coalesce, transport them to a
common representative before grouping. Joint convexity passes to the limit.

\pagebreak[3]
Now pass to the tangent cone at the median. The minimum cost is still \(C\), so~\eqref{cap}
forces the price to remain one. Merge coincident sites. Each multiplicity is at most \(m\),
as one sees by evaluating the cost at that site. Let \(l\) count the entries at the root
\(o\). Call the remaining sites \emph{positive} and write them as \(x_i=r_i u_i\), with
multiplicities \(n_i\). First variation gives
\begin{equation}\label{station}
 S(z):=\sum_i n_i[u_i,z]\le l|z|\qquad\text{for every cone vector }z .
\end{equation}

\begin{lemma}[Separation]\label{sep}
For distinct positive sites put \(d_{ij}=d(x_i,x_j)\), \(\theta_{ij}=\angle(u_i,u_j)\), and
\(s_{ij}=\sin(\theta_{ij}/2)\). Then
\[
 r_i-r_j\cos\theta_{ij}\ge (n_i/C)d_{ij},\qquad
 s_{ij}\ge\frac{n_i+n_j}{2C}.
\]
Consequently
\begin{equation}\label{sepdist}
 d_{ij}\ge(r_i+r_j)s_{ij},\qquad C d_{ij}\ge n_i r_i+n_j r_j .
\end{equation}
\end{lemma}
\begin{proof}
For an odd list the median is unique, and every minimizing sequence converges to it.
Indeed, suppose two sequences of approximate minimizers stay a positive distance apart.
Pass to a subsequence along which their separation and all distances to the sites converge.
At the midpoint, convexity of distance must become an equality in the limit at each site.
The squared-distance inequality then forces the distances to each site to differ in the
limit by the limiting separation. An odd number of such signed differences cannot sum to zero.

Move the \(n_i\) copies of \(x_i\) at a feasible velocity \(v\) in the sector of the two
rays. We claim that the derivative of the minimum cost is \(n_i\langle u_i,v\rangle\). The
new medians converge to the old root by uniform convergence of the cost functions and the
preceding argument. By the \(\cat\) quadrilateral inequality, the increments in squared
distance at the two centers differ by at most twice the product of the site and center
displacements. As \(r_i>0\), we can divide each increment by the corresponding sum of
distances. Evaluating each cost function at the other median now gives the claimed derivative.

Let \(e\) be the unit vector from \(x_i\) to \(x_j\) and set \(\alpha=n_i/C\). Maximality
and~\eqref{insertion} give
\[
 2\alpha\langle u_i,v\rangle\le |v|-\langle e,v\rangle .
\]
The choice \(v=e+2\alpha u_i\) is feasible for small positive time. It gives
\(|v|^2\le |v|\), hence \(-\langle e,u_i\rangle\ge\alpha\). Two sites on the same ray are
impossible, since moving the inner one toward the outer one increases the cost to first
order at no increase in price by~\eqref{insertion}. Opposite rays satisfy the bound directly.

The cosine law gives \(d_{ij}\ge(r_i+r_j)s_{ij}\). Adding the two endpoint inequalities yields
\((n_i+n_j)d_{ij}/C\le2(r_i+r_j)s_{ij}^2\le2d_{ij}s_{ij}\).
Adding them with weights \(r_i,r_j\) proves the last bound.
\end{proof}

\subsection{A site of maximum multiplicity}
\begin{proposition}\label{mass}
Some positive site has multiplicity \(m\).
\end{proposition}
\begin{proof}
Suppose every positive site has multiplicity at most \(m-1\). We compare a lower bound on
each row sum with an upper bound on their weighted average. Put \(B=B_m\) and set
\[
 w_{ij}=\min\{1,Cs_{ij}/B\},\qquad S_i=\sum_{j\ne i}n_jw_{ij}.
\]
Then \(w_{ij}\ge(n_i+n_j)/(2B)\) for \(i\ne j\) and
\(\sum_{j\ne i}n_j w_{ij}^2\ge k/2-l\) by~\eqref{station} at \(u_i\).
In the row of a site of multiplicity \(n\) write \(a=(n+1)/(2B)\).
Summing \(w=(w^2+a+(w-a)(1-w))/(1+a)\) gives
\begin{equation}\label{row}
 S_i\ge \frac k2-l+\frac{(k/2-n)(n+1)}{2B+n+1}
 +\sum_{j\ne i}n_j\frac{(w_{ij}-a)(1-w_{ij})}{1+a}.
\end{equation}

Let \(P=\sum_{i<j}n_i n_jd_{ij}\) over the positive sites. Since
\(Cd_{ij}\ge B(r_i+r_j)w_{ij}\) and \(\sum_i n_i r_i=C\), the average of the \(S_i\) with
weights \(n_i r_i\) is at most \(P/B\).

If \(l\ge1\), put \(N=k-l\) and give the root weight \(2C-N\) in~\eqref{wire}. This gives
\(P\le C(N-C)\le B(N-B)\). Yet the middle fraction in~\eqref{row} is at least
\(3m/(2(2B+m))>k/2-B\), by minimizing the numerator at an endpoint. Hence every
\(S_i>N-B\), a contradiction.

Thus \(l=0\) and~\eqref{wire} gives
\begin{equation}\label{avar}
 \sum_i n_i r_i(S_i-T)\le0,\qquad T=k^2/(4B).
\end{equation}
The case \(m=2\) is proved in Appendix~\ref{small}. For \(m\ge3\) put
\(\epsilon=(m-1)/(8m^2+1)\le2/73\), so \(T=m+1+\epsilon\).
By~\eqref{row},
\[
 S_i-T\ge
 \begin{cases}
 (2m-1)/(2B+m-1)-1/2-\epsilon>1/12,& n\le m-2,\\
 -1/(24m^2+2)-\epsilon>-1/(8m),& n=m-1 .
 \end{cases}
\]
Again the numerator in~\eqref{row} is minimized at an endpoint. The first fraction is at
least \(8/13\). Thus only sites of multiplicity \(m-1\) can contribute a deficit to~\eqref{avar}.

Choose a site \(A\) of largest radius among those with \(S_A\le T\). It has multiplicity \(m-1\).
At least two of the \(m+2\) remaining entries satisfy \(w_{Aj}<3/5\). Indeed
\(\sum(1-w_{Aj}^2)\le3/2\) counting repetitions. If at most one were this small, use
\(1-w\le5(1-w^2)/8\) except at the smallest entry, which is at least \(a=m/(2B)\ge36/73\).
This yields
\[
 S_A\ge m+1+a-\tfrac58(1/2+a^2)>T,
\]
since \(w-\tfrac58(1/2+w^2)\) has its minimum on \([36/73,1]\) at the left endpoint.

Each such neighbor has \(n_j\le m-2\) since \((m-1)/B>3/5\). In row \(j\), each copy of
\(A\) contributes at least \(2(m-2)/(5(2B+n_j+1))\) to the last sum of~\eqref{row}. Thus
\[
 S_j-T>\frac1{12}+\frac{2(m-1)(m-2)}{15m}\ge\frac{m-1}{12}.
\]
Also \(\theta=\theta_{Aj}<2\arcsin(3/5)\), so by Lemma~\ref{sep} and \(d_{Aj}\ge r_A\sin\theta\),
\[
 r_j/r_A\ge\cos\theta+\sin\theta/C\ge 7/25+24/(25C)>3/(2m)
\]
by minimizing at the endpoints and using \(C\le m+1/2\). Together these two entries
contribute more than \(2(m-1)r_A/(8m)\) to~\eqref{avar}. Since both have multiplicity at
most \(m-2\), at most two sites can have multiplicity \(m-1\). The two contributions
therefore exceed the entire possible deficit.
\end{proof}

\paragraph{Three sites.}
The multiplicity bound requires at least three distinct sites. If there are exactly three,
the two multiplicities \(n_2,n_3\) besides \(m\) sum to \(m+1\). If both were less than
\(m\), we would have \(n_2^2+n_3^2\le(m-1)^2+4\le m^2\), since this case requires
\(m\ge3\). The smallest enclosing disk would have diameter \(m\), contradicting \(C>m\)
by~\cite[Theorem 1.2]{ac}. Thus the multiplicities are \(m,m,1\), giving the required
partition and \(C\le\beta_m\).

\subsection{Excluding the root}
Assume henceforth there are at least four distinct sites. Call a site \(A\) of multiplicity
\(m\) the \emph{heavy site}. Suppose \(l\ge1\) entries are at the root. The \(t=m+1-l\ge2\)
remaining positive entries form a list \(B\), counted with repetitions. Set
\(p_i=-[u_A,u_i]\), \(Q=\sum_{i\in B}(1-p_i)\). Then \(S(u_A)=l-1+Q\le l\).

Apply the construction of Section~\ref{inputs} with \(h_b=S\). The maximizer \(Y\)
satisfies \(S(z)\le[Y,z]\), \(S(Y)=|Y|^2\le l^2\). Move the root entries to a positive site
\(x_i\). The price cannot increase. At each center \(z\) the new cost is at least
\[
 C-S(z)+l d(x_i,z)\ge C-[Y,x_i].
\]
Here \(d(x_j,z)\ge r_j-[u_j,z]\), and the last step uses the Lipschitz bound. Thus
\([Y,u_i]\ge0\) for all positive sites by maximality. In particular
\(m(l-1+Q)\le m[Y,u_A]\le |Y|^2\le l^2\).

If \(l\ge2\), the angular triangle inequality through \(Y/|Y|\) gives
\(p_i\le\sqrt{1-((l-1+Q)/l)^2}\). Averaging gives
\[
 1\ge(1-(1-Q)/l)^2+(1-Q/t)^2\ge9/8
\]
since \(l,t\ge2\) and \(0\le Q\le1\).

Thus \(l=1,\ t=m,\ Q\le1/m\). Let \(b=\max_{i\in B}r_i\) and let \(P_B\) be the sum of pair
distances in \(B\). As \(p_i\ge1/2,\ r_A\le1\) and \(d_{Ai}\ge r_A+p_i r_i\),
\[
 r_A+r_i-d_{Ai}=\frac{2(1-p_i)r_A r_i}{r_A+r_i+d_{Ai}}
 \le(1-p_i)\frac{b}{1+3b/4}.
\]
Using \(P=m\sum_{i\in B}d_{Ai}+P_B\le C(2m-C)\) as in Proposition~\ref{mass} yields
\(P_B+C(C-m)\le b/(1+3b/4)\).
For any two distinct positive sites of radii \(a\le b\), separation at the smaller radius gives
\begin{equation}\label{smaller}
 d\ge a/C+\sqrt{b^2-(1-C^{-2})a^2}\ge 2b/C .
\end{equation}
Indeed, \(d^2-2ad/C+a^2-b^2\ge0\) by Lemma~\ref{sep}. The smaller root is nonpositive and
the larger root is concave in \(a\), with minimum \(2b/C\) on \([0,b]\). At least \(m-1\)
pairs in \(B\) join the site of maximal radius \(b\) to another site, so
\(P_B\ge2(m-1)b/C\ge4b/5\). This contradicts
\[
 \tfrac18<C(C-m)\le \frac{b}{1+3b/4}-\frac45b
 \le\tfrac43(1-\sqrt{4/5})^2<\tfrac18.
\]
We have therefore reduced the problem to the heavy site \(A\) and \(m+1\) positive
\emph{light entries} at three or more distinct sites.

\section{Euclidean comparison by transposition}\label{four}
We now seek a single Euclidean configuration that preserves balance and controls the
lengths of several weighted sums. In a complete \(\cat\) cone, call a list \(y=(y_j)\)
\emph{stationary} if \(L_y(\mathbf{1})=0\).
A \emph{balanced Gram matrix} for \(y\) satisfies \(G\succeq0,\ G\mathbf{1}=0,\ G_{jj}=|y_j|^2\).
It passes a test \(b\ge0\) if
\begin{equation}\label{dom4}
 b^T G b\ge L_y(b)^2 .
\end{equation}
A \emph{pattern} specifies the allowed entries of a rectangular matrix. It admits \emph{row
comparison} if, for every nonnegative matrix supported on the pattern and every stationary
list indexed by its columns, a single balanced Gram matrix passes all rows as tests.
Transposition defines \emph{column comparison}.

\begin{lemma}[Transposition]\label{transpose}
Row comparison is invariant under transposition of the pattern.
\end{lemma}
\begin{proof}
Assume column comparison. We first extend it to an arbitrary list \(z=(z_s)\). Let \(c_j\)
be the columns of a nonnegative matrix supported on the pattern. Given \(a\ge0\) and
\(Y=F_z(a)\), we claim that there is a real matrix \(E\) whose \(s\)th column has length
\(|z_s|\) and such that
\begin{equation}\label{touch}
 |Ec_j|\ge L_z(c_j),\qquad E^TEa=([z_s,Y])_s .
\end{equation}
In particular \(|Ea|=|Y|\), and the bracket bound in Section~\ref{inputs} gives
\begin{equation}\label{anchor}
 d(F_z(c_j),Y)\le |E(c_j-a)| .
\end{equation}

\emph{The tangent construction.}
For \(Y\ne0\), take the logarithm map at \(Y\) and translate the image of the old root to
zero along the radial line. The tangent cone splits into this line and a transverse cone,
as follows by expanding the cone distance formula~\cite[Part II]{bh},~\cite[Section 4]{ac}.
Write the images as \((\xi_s,z'_s)\), where \(\xi_s=[z_s,Y/|Y|]\). The map is nonexpansive
and preserves norms by flatness of the sectors through \(Y\), treating opposite rays as a
line. Brackets can therefore only increase. Applying the map also to the test vector gives
\[
 L_z(b)^2\le(\xi^Tb)^2+L_{z'}(b)^2,\qquad
 \xi^Ta=|Y|,\qquad L_{z'}(a)=0 .
\]
For the last identity, first variation in a transverse direction \(w\) gives
\(2\sum_s a_s[z'_s,w]\le0\), the directional derivative of \(2h_a(x)-|x|^2\) at its
maximizer \(Y\). This holds first for realized directions and then for all directions by
continuity. If \(Y=0\), take \(\xi=0\) and \(z'=z\).
For \(a>0\), apply column comparison to the stationary list \((a_s z'_s)_s\), dividing the
\(s\)th entry of each test by \(a_s\). Undo the scaling and restore the axial coordinate to
obtain~\eqref{touch}. Compactness of the Gram matrices extends the result to \(a\ge0\),
since strong concavity makes \(F_z\) continuous.

We also need~\eqref{touch} when a single column \(c_i\) acquires an extra entry
\(\lambda>0\), all other columns are padded with zero and \(a\) is the enlarged column
\(c_i\). After the same tangent construction let \(v\) denote the extra transverse vector
and \(z'\) the remaining transverse list. Testing stationarity on the unit ball and at
\(v\), respectively, gives
\[
 L_{z'}(c_i)\le\lambda|v|\le\sum_s(c_i)_s|z'_s|
\]
with \(c_i\) here denoting the original column. Apply~\eqref{touch} to \(z'\) at this
\(c_i\) and interpolate the resulting Gram matrix with that of parallel vectors of the same
lengths. All tests remain valid, and we can make the \(c_i\)-sum have length
\(\lambda|v|\). Cancel this sum with the extra vector of weight \(\lambda\), then restore
the axial coordinate.

\emph{Separation.}
Suppose row comparison fails for a stationary list \(y\). Separate the prescribed diagonal
and the required row values from the closed convex cone
\[
 \left\{\big(\operatorname{diag}G,(b_s^TG b_s-h_s)_s\big):
 G\succeq0,\ G\mathbf{1}=0,\ h_s\ge0\right\}
\]
where \(b_s^T\) are the rows. Closedness follows because bounded diagonals bound all
entries of \(G\). Absorb the square roots of the nonnegative test multipliers into the rows
and test the separating inequality at \(G=xx^T\). This gives a matrix \(B\) with rescaled
rows, still denoted by \(b_s^T\), and a real diagonal matrix \(D\) such that
\begin{equation}\label{dualcomp}
 |Bx|^2\le x^TDx\quad(x\perp\mathbf{1}),\qquad
 \sum_s L_y(b_s)^2>\sum_j D_j|y_j|^2 .
\end{equation}
If \(D_i<0\), all other entries are positive by testing \(e_i-e_j\). Append the row
\(\sqrt{-D_i}\,e_i^T\) to \(B\) and set \(D_i=0\). Both inequalities persist.

\emph{Applying the construction.}
Choose a probability vector \(p\) with \(Dp\) constant, taking \(p=e_i\) if \(D_i=0\). Set
\(a=Bp\). Then
\[
 B-a\mathbf{1}^T=UD^{1/2},\qquad \|U\|\le1 ,
\]
since replacing \(x\) by \(x-p(\mathbf{1}^Tx)\) gives a vector in \(\mathbf{1}^\perp\)
without increasing \(x^TDx\). Now set \(z_s=F_y(b_s)\) and apply~\eqref{touch} to the
columns \(c_j\) of \(B\). If we appended a row, then \(p=e_i\) and \(a=c_i\), as required.
Put \(X_j=F_z(c_j)\). By the bracket bound, stationarity tested at \(Y\), and~\eqref{anchor},
\[
\begin{aligned}
 \sum_s|z_s|^2
 &=\sum_{s,j}b_{sj}[y_j,z_s]\le\sum_j[y_j,X_j]\\
 &\le\sum_j|y_j|\,|E(c_j-a)|
 \le\Big(\sum_jD_j|y_j|^2\Big)^{1/2}\|EU\|_F .
 \end{aligned}
\]
But \(\|EU\|_F^2\le\|E\|_F^2=\sum_s|z_s|^2\), contradicting~\eqref{dualcomp}.
\end{proof}

\begin{theorem}[Simultaneous comparison]\label{balance4}
A pattern admits row comparison if repeatedly deleting rows and columns with at most one
allowed entry leaves at most four rows or at most four columns. Before deletion, one may
replace any group of rows supported on a common triple of columns by a single row allowing
all three columns.
\end{theorem}
\begin{proof}
A stationary list of length one consists of the zero vector. Transposition therefore gives
comparison for any one test on any stationary list. For \(n=3,4\), balanced Gram matrices
form a compact convex set of affine dimension at most \(n(n-3)/2\), since the \(n\) row
equations on the off-diagonal entries are independent. For three vectors the unique
balanced Gram matrix thus passes all tests. Transposing gives comparison for any three
tests. For four vectors the dimension is at most two, so Helly's theorem and compactness
give comparison for all tests. Transposing once more gives comparison for any four tests.
Shorter lists follow by padding. The diagonal fixes tests with one entry, and transposition
handles columns with one entry.

To justify grouping, suppose comparison fails. Separation and rescaling give tests with
\(\sum_s(b_s^TG b_s-L_y(b_s)^2)<0\) for every balanced \(G\), after rescaling. Within each
group write \(P=\sum_s b_sb_s^T\) on the triple. A small perturbation within the triple
makes all off-diagonal entries positive and preserves strictness by compactness. Choose
\(d>0\) with \(d_i d_j=P_{ij}\) for \(i\ne j\), using \(d_i^2=P_{ij}P_{ik}/P_{jk}\). On
these three vectors take \(H=E^TE\) from~\eqref{touch} at \(d\). Since \(G-H\) restricted
to the triple has zero diagonal,
\[
 \sum_s(b_s^TG b_s-L_y(b_s)^2)\ge\operatorname{tr}((G-H)P)=d^TGd-L_y(d)^2.
\]
Thus a failure would persist after grouping.
\end{proof}

\begin{corollary}[Simultaneous comparison of triangles]\label{fourtri}
Let \(r_i u_i\) be positive sites in a spectral cone whose root is a median for weights
\(n_i>0\). Choose a set \(I\) of at most four indices and a family of triples such that
each index outside \(I\) occurs in at most one triple. We refer to \(I\) and the prescribed
triples as the chosen sets for this comparison.

There are Euclidean unit vectors \(e_i\) with \(\sum n_i e_i=0\) and
\(e_i\cdot e_j\ge[u_i,u_j]\) whenever \(i,j\) belong to a common chosen set. Every triangle
of points \(r_i e_i\) from a chosen set has perimeter at most twice the price of the three
original sites. The same directions work for all positive radii.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{balance4} to \(y_i=n_i u_i\) and the tests supported on chosen sets.
After grouping the tests on each triple, we may delete all columns outside \(I\).
Compactness extends the conclusion from finite families to all tests. Realize the resulting
Gram matrix by \(n_i e_i\).
Pair tests give the inner product bounds since the cone sum of two vectors is their sector
sum. For any original center \(z\), on each set there is a common \(w\) with \(|w|\le|z|\)
and \(e_i\cdot w\ge[u_i,z]\). Otherwise separation would give coefficients \(a_i\ge0\) with
\(\sum_i a_i[u_i,z]>|z|\,|\sum_i a_i e_i|\), contrary to~\eqref{dom4} with \(b_i=a_i/n_i\).
Thus \(|r_i e_i-w|\le d(r_i u_i,z)\), so no weighted median cost on a chosen set increases.

For three distinct image points \(x_i\) in cyclic order put
\(v_i=(x_{i+1}-x_i)/|x_{i+1}-x_i|\) and \(a_i=|v_i-v_{i-1}|/2\). For any \(w\),
\[
 \tfrac12\operatorname{perim}
 =\tfrac12\sum_i(v_{i-1}-v_i)\cdot(x_i-w)
 \le\sum_i a_i|x_i-w| .
\]
The \(a_i\) are the side lengths of the triangle with vertices \(v_i/2\), which lies in a
disk of diameter one. Minimize over \(w\) and apply the three-site bound of
Section~\ref{inputs}. For a degenerate triangle the pair bound on its two extreme points suffices.
\end{proof}

\section{Four sites in orders five and seven}\label{five}
Suppose there are exactly four sites and \(m\in\{2,3\}\). Three perimeter bounds and one
additional inequality will suffice in both orders. Write \(A=R u_A\) for the heavy site and
\(X_i=r_i u_i\) for the light sites, labeled so that their multiplicities are
\(n=(m-1,1,1)\). Set
\[
 \tau=\frac m{B_m},\qquad
 Y=2\tau\Big(R+\frac1m\sum_i n_i r_i\Big).
\]
After any common rescaling, the price \(\delta\) satisfies \(2\delta=(B_m/C)Y<Y\).
Use Corollary~\ref{fourtri} on all four indices. Write
\[
 p_i=-e_A\cdot e_i,\quad z_i=n_i(1-p_i),\quad c_i=1-\frac{2n_i-1}{2m}.
\]
Relabel equal-weight sites so that \(z_2\ge z_3\) and, for \(m=2\), also \(z_1\ge z_2\).
For each cyclic permutation \((j,i,l)\) of \((1,2,3)\), balance gives
\begin{equation}\label{polygon}
 \sum_i z_i=1,\qquad 0\le z_j\le c_j,\qquad
 b_j:=-e_i\cdot e_l=\frac{m(c_j-z_j)}{n_i n_l}-1 .
\end{equation}
Indeed, square \(me_A+n_j e_j=-n_i e_i-n_l e_l\) and use \(b_j\ge-1\).
Define \(L_t(a,b)=\sqrt{a^2+2tab+b^2}\), \(q_i=L_{p_i}(r_i,R)\) and
\[
 P_j=q_i+q_l+L_{b_j}(r_i,r_l).
\]
The comparison gives \(d(A,X_i)\ge q_i\), and each image triangle has perimeter \(P_j\le2\delta<Y\).

\paragraph{A fourth inequality.}
In order seven, the wire inequality with weights \(2,1,1\) on \(A,X_1,X_3\) gives
\(q_1+q_3+d(X_1,X_3)/2\le2\delta\). Multiply by \(C/B_m>1\) and apply~\eqref{sepdist} to
the last distance to obtain
\begin{equation}\label{extra7}
 E_7:=q_1+q_3+\tau(2r_1+r_3)/6<Y .
\end{equation}

In order five, extend the ray through \(X_3\) to \(t u_3\) with \(t>r_3\). Put
\(d=d(X_2,X_3)\). Apply~\eqref{insertion} at \(X_2,X_3\) and compare the triangle on
\(A,X_1,t u_3\) using the same unit vectors. This gives
\[
 q_1+L_{p_3}(R,t)+L_{b_2}(r_1,t)
 \le 2\delta+t-r_3+d(X_2,t u_3)-d .
\]
Subtract \(2t\) and let \(t\to\infty\). Since \(L_s(a,t)-t\to sa\), we get
\[
 q_1+p_3R+b_2r_1+2r_3+
 \frac{r_2^2-(d-r_3)^2}{2r_3}\le2\delta .
\]
Here the last term equals \(d+r_2[u_2,u_3]-r_3\) by the cone law of cosines.
If \(d\le r_3+r_2/2\), then \(|d-r_3|\le r_2/2\). Indeed, the chord between the endpoints
in~\eqref{smaller} gives \(d\ge b-a/5\) for the larger and smaller radii \(b,a\), since \(C\le5/2\).
Use \(r_2^2/(2r_3)\ge r_2-r_3/2\) in this case. Otherwise use the wire bound on
\(A,X_2,X_3\). Thus at least one of the two expressions
\begin{equation}\label{extra5}
 E_-:=q_1+p_3R+b_2r_1+\tfrac34r_2+\tfrac{13}8r_3,\qquad
 E_+:=q_2+q_3+\tfrac14r_2+\tfrac12r_3
\end{equation}
is strictly less than \(Y\).

\begin{lemma}[Four-site inequality]\label{supports}
On the ordered polygon~\eqref{polygon}, for all nonnegative radii,
\[
 \max\{P_1,P_2,P_3,E\}\ge Y
\]
for \(E=E_7\) if \(m=3\), and separately for \(E=E_-,E_+\) if \(m=2\).
\end{lemma}
\begin{proof}
For fixed radii, each expression is concave in \(z\). Divide the polygon by one straight
cut and choose a fixed convex combination of the four expressions on each side. It suffices
to bound that combination below at the vertices of the two regions. At each vertex use
\[
 L_t(a,b)\ge u a+\big(tu+\sqrt{(1-t^2)(1-u^2)}\big)b
 \quad (|t|,|u|\le1)
\]
by projecting two unit directions onto a line. Choose the projections on the three light
edges first. Then choose those on \(q_i\) to meet the target coefficient of each \(r_i\).
The coefficient of \(R\) exceeds its target at every vertex. Appendix~\ref{supports-app}
gives one projection rule for each region.
\end{proof}
This contradicts the four strict inequalities and settles order five. In order seven only
the case of four distinct light sites remains.

\section{Triangles through a common edge}\label{star}
Let \(m\ge3\). Fix a light site and apply Corollary~\ref{fourtri} to all triangles sharing
the edge from \(A\) to that site. Use distinct sites in the comparison, then repeat each
direction according to its multiplicity. Denote the Euclidean unit vectors by
\(e_A,e_0,\ldots,e_m\) and their radii by \(R,r_0,\ldots,r_m\). Write \(\delta\) for the
price after any common rescaling. Put \(x=1/m\) and \(\kappa=m/C\). Then
\[
 \delta=\kappa\Big(R+x\sum_{i=0}^m r_i\Big),\qquad \kappa<K_m:=\frac1{1+x^2/8}.
\]
Define \(t_i=1+e_A\cdot e_i,\ g_{ij}=1-e_i\cdot e_j\).
Take inner products in \(m e_A+\sum e_i=0\). Bounding the norm of the remaining sum after
removing one or two light entries then gives
\begin{equation}\label{balance}
 \sum_i t_i=1,\quad 0\le t_i\le1-x/2,\quad
 \sum_j g_{ij}=1+mt_i,\quad
 g_{ij}\ge m(t_i+t_j-1)+3/2\quad(i\ne j).
\end{equation}
For each light pair \(i,j\) whose triangle with \(A\) is compared we have
\begin{equation}\label{per}
 q_i+q_j+\ell_{ij}\le2\delta,\qquad
 q_i=\sqrt{R^2+2Rr_i(1-t_i)+r_i^2},\quad
 \ell_{ij}=\sqrt{(r_i-r_j)^2+2r_i r_j g_{ij}} .
\end{equation}
This includes coincident entries since \(q_i\le d(A,X_i)\le\delta\). We repeatedly project
the long edges using
\begin{equation}\label{projq}
 q_i\ge pR+r_i f_p(t_i),\qquad
 f_p(t)=p(1-t)+\sqrt{(1-p^2)t(2-t)}\quad(0\le p\le1).
\end{equation}
The Gram matrix may depend on the common edge. The next estimate relates a single light
radius to the total deficit of the radii, uniformly in that choice.

\begin{lemma}[Deleting one light entry]\label{delete}
Normalize the largest light radius to one and put \(D=\sum_i(1-r_i)\). For every \(j\) and
\(0\le T\le t_j\),
\[
 (1+x-x^2)r_j\ge
 \min\{1,T+\tfrac x2\sqrt{1-T^2}\}-x^2-(x-x^2)D .
\]
\end{lemma}
\begin{proof}
Before deletion the light entries occupy at least three sites, so the \(m\) remaining ones
occupy at least two. By~\eqref{sepdist} the coefficient of each remaining radius in the
lower bound for the light pair sum is at least \(n(m-n)/C\ge(m-1)/C\), where \(n\) is its
residual site multiplicity. Give these entries unit weight and \(A\) weight \(m\)
in~\eqref{wire}. Divide by \(m\kappa\) and use~\eqref{projq} with \(p=\kappa\) and
\(\sqrt{\kappa^{-2}-1}>x/2\). With \(h(t)=t-\tfrac x2\sqrt{t(2-t)}\), this gives
\[
 (1+x-x^2)\sum_{i\ne j}r_i
 \le m+1-D+\sum_{i\ne j} r_i h(t_i).
\]
The last sum is at most \(h(1-T)_+\), since \(h_+\) is convex, vanishes at zero,
\(r_i\le1\), and \(\sum_{i\ne j}t_i\le1-T\). Rearrangement proves the claim.
\end{proof}

\subsection{Choosing a light site of maximal radius}
Choose the edge from \(A\) to a light site of maximal radius. Normalize \(r_0=1\) and write
\(u=t_0=1-\cos\alpha\), \(d_j=1-r_j\) and \(t_j=1-\cos\beta_j\) for \(1\le j\le m\). Thus
\(D=\sum_j d_j\). Choose \(0\le p,q\le1\) with \(\kappa_0=(p+q)/2>\kappa\) and put
\(s=\sqrt{1-q^2}\). Define
\[
 A_0=2\kappa_0(1+x(1-D))-1-f_p(u),\qquad B(t)=1-f_q(t).
\]
By~\eqref{per} and~\eqref{projq},
\begin{equation}\label{shortedge}
 \sqrt{d_j^2+2r_jg_{0j}}<d_j+A_0+r_j B(t_j).
\end{equation}
For the choices below \(q\ge s\ge(m-1)(1-q)\), so
\(\sum B(t_j)\le m(1-q)+(q-s)(1-u)\le1\).
Since \(\ell_{0j}\ge d_j+r_jg_{0j}\) by projection,~\eqref{balance} forces \(A_0>0\).
With \(p=q=1\), summing~\eqref{shortedge} and adding \(D\) gives
\[
 \sqrt{1+2m(m+1)u}=|(m+1)e_0+m e_A|
 \le\sum_{j=1}^m |e_0-e_j|\le 3+(m-1)u .
\]
Squaring and canceling \(2-u\) gives \(u\le 4/(m-1)^2\).

\paragraph{Two bounds for one edge.}
Write \(B=B(t_j)\), \(c=1-B\), \(F=1-c^2\). Squaring~\eqref{shortedge} yields
\begin{equation}\label{edgecost}
 2g_{0j}\le(A_0+B)^2+d_j\left(F+\frac{A_0(2+A_0)}{r_j}\right).
\end{equation}
Write \(G(A_0,B,d_j)\) for half the right side. It is increasing in all three variables on
\(A_0\ge0,\ 0\le B\le1,\ 0\le d_j<1\), and jointly convex in \(A_0,B\), since
\(2G=((A_0+d_j+(1-d_j)B)^2-d_j^2)/(1-d_j)\).

For \(m\ge4\), a second bound removes the reciprocal radius. Write \(q=\cos\lambda\),
\(\theta=|\beta_j-\lambda|\), \(\chi=\alpha+\lambda\) and \(W=1+A_0-\cos\chi\). In our
applications \(\alpha<\pi/3,\ \beta_j<\pi/2,\ \lambda<\pi/8\), so
\(\theta+\chi\le\alpha+\max\{\beta_j,2\lambda\}<\pi\). Thus
\(g_{0j}\le G_*:=1-\cos(\theta+\chi)\). In~\eqref{edgecost} we may replace the coefficient
of \(d_j\) by
\begin{equation}\label{chord}
 T(W)+\sin\chi\,s_*+\sqrt{W(2+A_0)}
\end{equation}
when \(c\ge c_*\ge0,\ \sin\theta\le s_*\). One can always use \(T(W)=1+W^2/4\). For
\(W\le2c_*\) we may instead use \(T(W)=1-c_*^2+c_*W\).

To see this, regard the right side of~\eqref{edgecost} as an increasing convex function of
\(d_j\). Join its value at zero to its first intersection with \(2G_*\) and extend the
chord beyond this point. If the intercept is already at least \(2G_*\), any nonnegative
slope suffices. Otherwise the chord has slope
\(F+S+\sqrt{S^2+A_0(2+A_0)F}\), where
\[
 S=G_*+A_0-(1+A_0)B=Wc+\sin\chi\sin\theta,\qquad
 S^2+A_0(2+A_0)F=W(1+A_0-\cos(2\theta+\chi)).
\]
Now \(1-c^2+Wc\le T(W)\), which proves~\eqref{chord}.

\subsection{The strict bound for formats without the partition}\label{nosingleton}
Assume \(m\ge3\) and the format admits no partition of weights \(m,m,1\). If \(C>B_m\),
Proposition~\ref{mass} gives a site of multiplicity \(m\). Any singleton would complete the
partition. Hence all sites have multiplicity at least two. By Section~\ref{extremal} there
are at least three light sites. Thus \(m+1\ge6\) and \(m\ge5\).

Consequently \(t_i\le1/2\), \(d_i\le D/2\), and at least one edge from the chosen light
site vanishes. Use \(p=q=1\) in~\eqref{edgecost}. Put \(b=mu/2\), \(a=1+b-D\). Then
\(0\le b\le 2m/(m-1)^2\le5/8\) and \(A_0=2xa>0\). Omitting one zero edge and using
\(\sum_{j\ge1}t_j^2\le1/2\) gives
\[
 2+4b\le \frac{16}{25}a^2+\frac45a+\frac12+
 D\left(\frac34+\frac{(2a/5)(2+2a/5)}{1-D/2}\right)
\]
since \(4x(1-x)\le16/25\). Yet the left side minus the right, multiplied by \(200(1-D/2)>0\), is
\[
 12+(36+32a^2)D+27(1-a)^2+b(214+170a-325b)>0
\]
by \(a=1+b-D\) and \(b\le5/8\). This contradiction proves the bound.

For \(m=1,2\), every format with all entries at most \(m\) admits the partition. A larger
entry gives exponent at most \(m\) by expanding in the remaining factors. This proves the
strict bound in Theorem~\ref{format} without any polynomial coefficient tests.

\section{All odd orders at least nine}\label{large}
Let \(m\ge4\). We use the balance identity twice. Projection onto \(e_A^\perp\) gives a
lower bound on a sum of sines. When a single angle is large, the pair bound
in~\eqref{balance} lets us give that edge extra weight.

\paragraph{The projections.}
Use the constants \(a,b,v_0\) from Appendix~\ref{outerapp}, where
\(a^2<1/8\) and \(1/2<b<1\). Put
\[
 U(t)=\frac{(1-t^2,2t)}{1+t^2},\qquad
 (h,g)=U(ax),\qquad v=\frac{\sqrt{u/2}}x\le\frac{\sqrt2}{1-x}.
\]
Thus \(\sin\alpha=2xv\sqrt{1-x^2v^2}\). With \((p,q)=(h,1)\),
positivity of \(A_0\) gives
\begin{equation}\label{Dstar}
 D<1+\frac{hu-g\sin\alpha}{(1+h)x}
 \le 1+x(v^2-2a\ell v)=:D_* ,
\end{equation}
where \(\ell\) is a nonnegative lower bound for \(\sqrt{1-x^2v^2}\).

For the second projection use \((p,q)=(1,h)\), except in order nine when \(v\ge v_0\). In
that range take \(p=q\) equal to the first coordinate of \(U(x/4)\).
Both choices satisfy \(q\ge s\ge(m-1)(1-q)\) and \(\kappa_0>\kappa\). Indeed,
\((1+h)/2\ge K_m\). In order nine the five light entries occupy at least three sites, so
one is a singleton. Together with the heavy site it yields the partition, and~\eqref{split}
gives \(C\ge\beta_4\). Hence \(\kappa\le4/\beta_4<p\) for the equal projections.

\paragraph{A weighted angular sum.}
Let \(L=\max\{1/2,t_1,\ldots,t_m\}\) and \(\psi(t)=\sqrt{t(2-t)}\).
Give each edge weight \(w_j=1\). If \(L>b\), increase the weight
of the unique edge with \(t_j=L\) by \(\rho\ge0\). Otherwise put
\(\rho=0\). For \(A\ge A_0\) define the convex functions
\[
\begin{aligned}
 \Phi(t)&=(A+B(t))^2+2sA\psi(t)=A^2+2A(1-q+qt)+B(t)^2,\\
 J_\rho(t)&=(1+\rho)\Phi(t)+\Phi(1-t)+(m-2)\Phi(0)\\
 &\quad-2sA\big((2+\rho)\psi(t)-\psi(u)\big)-\rho\big(2m(t+u-1)+3\big).
\end{aligned}
\]
Since \(B(t)\ge B(0)\) for \(t\ge2s^2\) and \(1-L\ge x/2\ge2s^2\), both \(\Phi(L)\) and
\(\Phi(1-L)\) are
at least \(\Phi(0)\). Maximizing on \(0\le t_j\le L,\ \sum t_j\le1\)
gives
\[
 \sum_j w_j\Phi(t_j)\le (1+\rho)\Phi(L)+\Phi(1-L)+(m-2)\Phi(0).
\]
Indeed, the unweighted sum attains its maximum at \((L,1-L,0,\ldots)\), and only a largest
entry can carry extra weight.

On the other hand, \(\sum_{j\ge1}w_j\psi(t_j)\ge(2+\rho)\psi(L)-\psi(u)\).
For \(L>1/2\), project balance onto \(e_A^\perp\) and use the
triangle inequality at a largest entry. For \(L=1/2\), all entries
including \(u\le4/9\) are at most \(1/2\) and sum to one, so
concavity gives \(\sum_{i\ge0}\psi(t_i)\ge2\psi(1/2)\).

Subtract the sine terms and apply the pair bound in~\eqref{balance} to the extra weight.
Summing~\eqref{edgecost} then gives
\begin{equation}\label{goal}
 2(1+mu)\le J_\rho(L)+D\max_j w_jG_j,
\end{equation}
where \(G_j\) bounds the coefficient of \(d_j\). For \(t_j\le b\) we use~\eqref{chord}. For
\(t_j>b\) we use~\eqref{edgecost} with Lemma~\ref{delete}. By convexity it suffices to
bound \(J_\rho\) at the endpoints of \([1/2,b]\) and \([b,1-x/2]\). Appendix~\ref{outerapp}
shows that the right side of~\eqref{goal} is strictly smaller than the left, a contradiction.

\section{Four distinct light sites in order seven}\label{orderseven}
It remains to treat order seven when the four light sites are distinct. The heavy site and
any singleton give a partition of weights \(3,3,1\). By~\eqref{split}, \(C\ge\beta_3\), so
\(\kappa=3/C\le\sqrt{35}/6<K:=71/72\).
Write the light radii in decreasing order as \(x_1\ge x_2\ge x_3\ge x_4>0\), put
\(3\mu=\sum_i x_i\), and let \(d_{ij}=d(X_i,X_j)/\kappa\). By~\eqref{smaller}, for \(i<j\),
\begin{equation}\label{seven-distance}
 d_{ij}\ge x_j/3+\sqrt{(x_i^2-x_j^2)/K^2+x_j^2/9}\ge x_i-x_j/3 ,
\end{equation}
where the last step follows by concavity in \(x_j/x_i\).

\paragraph{A common angular loss.}
The Euclidean directions depend on the common edge. To combine different comparisons, we
keep track of the original quantities \(a_i=1+[u_A,u_i]\). They satisfy \(0\le a_i\le t_i\)
whenever the pair \(A,i\) is compared.

Apply~\eqref{wire} with weight \(\rho n\) at \(A\) and unit weights at the first \(n\)
light sites. Choose \(\rho>0\) so that \(c=K(1+\rho)^2/(4\rho)\le1\). Divide by \(\rho n\),
multiply by \(K/\kappa>1\) and use \(\delta=\kappa(R+\mu)\). Dropping the factor
\(K/\kappa\) on the long edges and projecting as in~\eqref{projq} gives
\begin{equation}\label{lightwire}
 \sum_{i\le n}x_i(c-f_c(a_i))\ge
 c\Big(\sum_{i\le n}x_i-n\mu\Big)+\frac{K}{\rho n}\sum_{i<j\le n}d_{ij}.
\end{equation}
This also holds with \(t_i\) in place of \(a_i\) if the comparison covers these long edges,
by projecting the image edges directly.

\paragraph{Convexity in the angles.}
For a compared triangle with light radii \(x,w\) and angular variables \(u,v\), put
\(Q(x,u)=\sqrt{R^2+x^2+2Rx(1-u)}\). By~\eqref{per},
\begin{equation}\label{convexseven}
 \begin{aligned}
 g_{ij}&\le L(x,w;u,v):=\frac{(2\delta-Q(x,u)-Q(w,v))_+^2-(x-w)^2}{2xw}\\
 &\le W_p(x,w;u,v):=\frac{(2K\mu-x f_p(u)-w f_{2K-p}(v))_+^2-(x-w)^2}{2xw}
 \end{aligned}
\end{equation}
for \(2K-1\le p\le1\). Both bounds are convex in \((u,v)\), since the square of the
positive part is convex and nondecreasing. We first maximize a sum of the bounds \(L\) over
the vertices of the angular polytope. We can then choose a projection separately at each
vertex by the same rule.

Normalize \(\sum_i x_i=4\). Fix \(\rho=17/20\) in~\eqref{lightwire} and write
\[
 s_i=x_i(c-f_c(a_i)),\qquad S=s_1+s_2+s_3,\qquad
 z=1-x_4,\quad r=1+z/3,\quad \Delta=x_1-x_3 .
\]
Thus \(r\) is the mean of the three largest radii. We will bound their individual losses
\(s_i\) from above and their sum \(S\) from below.

\begin{lemma}[Bounds on the three largest radii]\label{losslemma}
We have \(0\le z<1/3\). There is a constant \(E>0\) common to all three equal subintervals
of this range. On each subinterval there are \(b>0\) and \(0<\eta\le bE\) such that
\[
 x_1-r\le E,\qquad
 s_i\le\big(\eta+b(r-x_i)\big)_+\quad(i\le3),\qquad
 S>3\eta+\frac23(b-\eta/E)\Delta .
\]
\end{lemma}
\begin{proof}
We describe the reductions here and give the estimates in Appendix~\ref{sevenapp}. First
compare \(A\) and the three light sites of largest radii, keeping the fourth direction in
the balance equation. If \(x_4\le2/3\), the three triangle bounds in~\eqref{convexseven}
force the sum of their angular parameters below the minimum allowed by~\eqref{lightwire}. A
comparison through the light site of largest radius then bounds \(x_1-r\).

To bound \(s_i\), choose the common edge through site \(i\). For a fixed central parameter
\(u\), the other three angular parameters sum to \(1-u\). The inequalities
\(g_{ij}\ge3(u+v)-3/2\) and~\eqref{convexseven} yield a common upper bound on them. This
bound is at least half their sum, so every vertex has one zero entry and one entry at the
upper bound. The resulting restriction on \(u\) controls \(s_i\), since \(a_i\le u\) and
\(c-f_c\) is convex and vanishes at zero.

For the lower bound on \(S\), apply~\eqref{lightwire} twice. On the first three light sites
use separation. On all four use the fact that the sum of the four light directions in a
common comparison has norm three. Subtracting the upper bound on \(s_4\) gives a second
estimate for \(S\). Appendix~\ref{seventable} combines them.
\end{proof}

To finish, put \(d_i=r-x_i\) for \(i\le3\). Taking the chord on \([-E,0]\) gives
\[
 (\eta+bd_i)_+\le\eta+bd_i+(b-\eta/E)(-d_i)_+ .
\]
Since the three \(d_i\) sum to zero, the sum of their negative parts equals the largest
absolute deviation, which is at most \(2\Delta/3\). Summing the individual bounds for
\(s_i\) therefore contradicts the lower bound for \(S\) in Lemma~\ref{losslemma}. This
settles order seven.

\begin{proof}[Completion of Theorems~\ref{thm} and~\ref{format}]
Section~\ref{nosingleton} proves the strict bound for formats without the partition. For
\(m\ge2\), suppose \(C>\beta_m\). Proposition~\ref{mass} gives a heavy site. With three
sites the rectangular theorem gives \(C\le\beta_m\). With more sites,
Section~\ref{extremal} excludes the root, and Sections~\ref{five},~\ref{large}
and~\ref{orderseven} rule out all remaining configurations. Thus \(C\le\beta_m\).

For formats admitting the partition, splitting as in~\eqref{split} gives the reverse
inequality. When \(m=1\), the partition case is exactly the three-factor theorem. Finally,
a nonzero vector has rank one, and Section~\ref{inputs} gives the even-order formula.
\end{proof}

\paragraph{Acknowledgment.}
OpenAI's GPT-6.3 Astra assisted with the research and preparation of the original manuscript.

\appendix

\section{The five-entry row estimate}\label{small}
We finish Proposition~\ref{mass} for \(m=2\), when all five multiplicities are one. Each
row has four entries \(b\le c\le d\le e\) of \(w\), with \(b\ge a=\sqrt{15}/8\) and sum of
squares at least \(5/2\). For \(1/2\le t\le5/8\) put
\[
 f(t)=a+\sqrt{t-a^2}+\sqrt{3/2-t}+1-T,\qquad T=25a/4 .
\]
If \(b^2+c^2\ge t\), the row sum is at least \(T+f(t)\). Indeed, the partial sums of the
four squares dominate those of \(a^2,t-a^2,3/2-t,1\), using \(e\le1\) for the third sum.
This gives the claim by concavity of the square root, or by summing the truncated squares
\(\min\{x,u\}\) and integrating against \(du/(4u^{3/2})\).

Every row satisfies the hypothesis for \(t=1/2\), since \(d,e\le1\). Squaring gives
\[
 f(4/7)>0,\qquad f(1/2)+\tfrac75 f(5/8)>0.
\]
Choose \(A\) with \(S_A\le T\). Call the two entries \(i,j\) corresponding to \(b,c\) near
and the other two far. Then \(b^2+c^2<4/7\), so \(c^2<p:=4/7-a^2\). By~\eqref{station},
both far entries have squared half-angle sine from \(A\) greater than \(13/14\). The
angular triangle inequality therefore bounds the half-angle sine between each near and each
far entry from below by
\[
 \sqrt{13(1-p)/14}-\sqrt{p/14}>5/8.
\]
The half-angle sine of \(ij\) also exceeds \(5/8\). Put \(U=(u_A,u_i,u_j)\) and
\(Y=F_U(\mathbf{1})\). Stationarity of the full list gives \(|Y|\le2\). Summing
\(h_{\mathbf{1}}(u)\le[Y,u]\) over \(u\in U\) gives \(9-4\sum_{\{v,w\}\subset U}s_{vw}^2\le |Y|^2\),
so \(s_{ij}^2>5/4-4/7\).

Each other row now has at most one entry below \(5/8\), and \(a^2+(5/8)^2=5/8\). Thus its
excess is at least \(f(5/8)>0\). As in Proposition~\ref{mass}, each near radius is at least
\(r_A(1-2p+\tfrac45\sqrt{p(1-p)})>7r_A/10\). The two near rows already offset the entire
deficit in~\eqref{avar}.

\section{Fixed projections for the four-site inequality}\label{supports-app}
In each row, normalize the weights \(w\) to sum to one and apply them to
\((P_1,P_2,P_3,E)\). Use the same projection parameters \(d\) at every vertex of the
indicated region.
\[
\renewcommand{\arraystretch}{1.15}\setlength{\arraycolsep}{.82em}
\begin{array}{ccccc}
\toprule
\text{Order}&\text{Region}& E &\text{Relative weights }w&\text{Projections }d\\
\midrule
 5&z_1\le5/8&\text{either}&(4,6,7,0)&(-2,5,-2)/21\\
 5&z_1\ge5/8&E_-&(1,5,6,2)&(0,1,-1)/4\\
 5&z_1\ge5/8&E_+&(0,4,5,3)&(0,1,0)/4\\
\addlinespace[.25em]
 7&z_2\le7/10&E_7&(1,2,2,0)&(0,-1,1)/4\\
 7&z_2\ge7/10&E_7&(2,1,5,2)&(-1,-1,1)/4\\
\bottomrule
\end{array}
\]
Using cyclic indices for the light sites, expand the convex combination as
\[
 a_0R+\sum_i(a_i r_i+B_i q_i)+\sum_j w_j L_{b_j}(r_{j+1},r_{j+2}).
\]
For the last three norms use \(L_{b_j}(x,y)\ge u_jx+v_jy\), where
\[
 (u_j,v_j)=\sqrt{(1+b_j)(1-d_j^2)/2}\,(1,1)
                  +d_j\sqrt{(1-b_j)/2}\,(1,-1).
\]
Indeed \(L_{b_j}^2=(1+b_j)(x+y)^2/2+(1-b_j)(x-y)^2/2\).
On \(q_i\) choose the first projection coefficient to be
\[
 h_i=\max\left\{p_i,\,
 \frac{2\tau n_i/m-a_i-w_{i-1}u_{i-1}-w_{i-2}v_{i-2}}{B_i}\right\}.
\]
Only \(w_1,w_2,w_3\) are indexed cyclically. Each \(r_i\) now has at least its required
coefficient. At every vertex \(h_i\le1\) and the coefficient of \(R\) satisfies
\[
 a_0+\sum_i B_i\big(p_i h_i+\sqrt{(1-p_i^2)(1-h_i^2)}\big)>2\tau .
\]
To check the vertices, eliminate \(z_3\) and intersect the boundary lines
from~\eqref{polygon}, the ordering and the cut in pairs. Four feasible vertices remain in
each row except the fourth, which has five. In order five raise the target \(\tau\) to
\(96825/10^5\). Round each radical down to a multiple of \(10^{-6}\) and subtract another
\(10^{-6}|d_j|\) from both light coefficients to allow for either sign. This can only raise
\(h_i\), and the projection coefficient on \(R\) decreases for \(h_i\ge p_i\). The surplus
still exceeds \(1/20000\), proving Lemma~\ref{supports}.

\newpage
\section{Polynomial bounds for the common edge}\label{outerapp}

\paragraph{Bernstein coefficients.}
Rescale each interval of the box to \([0,1]\). In each variable choose \(n\) at least as
large as the degree. To compute the coefficient at index \(i\), replace \(t^j\) by
\(\binom ij/\binom nj\), with \(\binom ij=0\) for \(i<j\), and extend linearly. The
resulting coefficients bound the polynomial from above and below because
\[
 t^j=\sum_{i=0}^n\frac{\binom ij}{\binom nj}\binom ni t^i(1-t)^{n-i}
\]
and the basis functions are nonnegative and sum to one. All the checks below use integer
arithmetic after clearing denominators.

\paragraph{Parameters.}
In Section~\ref{large} take \(a=6/17\), \(b=31/40\), \(v_0=11/16\).
For equal projections in order nine,
\(p=255/257>\sqrt{63}/8=4/\beta_4\).
Write \(D=yD_*\) in~\eqref{Dstar}. Since
\(v\le\sqrt2/(1-x)<19/10\), it suffices to test the following
domains in \((x,v,y)\).
\[
\begin{aligned}
 \mathrm I&=[0,1/5]\times[0,19/10]\times[0,1],\\
 \mathrm{II}&=\{1/4\}\times[0,11/16]\times[0,1],\\
 \mathrm{III}&=\{1/4\}\times[11/16,19/10]\times[0,1].
\end{aligned}
\]
Use \((p,q)=(1,h)\) on domains I and II and equal projections on III.
Let \(X,V\) be the upper endpoints for \(x,v\).
Write \([\,\cdot\,]_-\) for rounding down to a multiple of
\(10^{-3}\) and set \(\ell=[\sqrt{1-V^2/16}]_-\).
Then \(2xv\ell\le\sin\alpha\le2xv\).

Let \(A,w,S\) bound \(A_0,W,\sin\chi\) from above.
For \(A\) replace \(\sin\alpha\) by its lower bound in \(A_0\).
For \(w,S\) first expand the exact expressions, then replace
\(\sin\alpha\) by \(2xv\). Its coefficient in \(W\) is
\(s-\sqrt{1-p^2}\), nonnegative throughout.

\paragraph{Angular sum.}
Let \(d=1-x/2\). For the two intervals for \(L\), take
\[
 (e,\rho,z)=
 \begin{cases}
 (1/2,0,b),& L\le b,\\
 (d,x(b+x/2),1-b),&L>b.
 \end{cases}
\]
Here \(e\) is the endpoint other than \(b\), and \(z\) bounds all angular parameters
\(t_j\), \(j\ge1\), except the one carrying extra weight when \(L>b\).
For \(t=b,e\) obtain \(\widehat J_\rho(t)\) by replacing
\(\psi(u)\) by \(2xv\), and \(\psi(t),\psi(1-t)\) by their
rounded lower bounds. At \(t=d\) use instead
\[
 [\sqrt{1-X^2/4}]_-,\qquad x[\sqrt{1/X-1/4}]_- ,
\]
respectively. These replacements increase the sum, as the formula
for \(\Phi\) shows for the terms in \(1-t\). Put
\[
 \Delta=\widehat J_\rho(b)-\widehat J_\rho(e),\qquad
 M=2(1+mu)-\widehat J_\rho(b).
\]
Thus \(\Delta>0\) gives \(J_\rho(L)\le\widehat J_\rho(b)\).

\paragraph{Radial coefficients.}
On \([0,z]\), the maximum of \(\theta\) occurs at \(z\), since
\(\arccos(1-z)\ge2\lambda\). In~\eqref{chord} take
\[
 c_*=q(1-z)+s[\psi(z)]_-,\qquad
 s_*=q\big([\psi(z)]_-+10^{-3}\big)-s(1-z).
\]
Use the linear bound \(T(w)\) whenever \(L>b\) or the domain is II. Otherwise use the
quadratic bound.
For the exceptional edge use \(F\le f=1-(1-\widehat B(d))^2\),
where \(\widehat B(d)\) uses the same lower bound for \(\psi(d)\).
Lemma~\ref{delete} implies
\[
 (1+x-x^2)r_j\ge E=b+\tfrac x2[\psi(1-b)]_--x^2-(x-x^2)D.
\]
On domain II replace \(E\) by \((2E+3(1+x-x^2)(1-D))/5\), using \(r_j\ge1-D\).

Put \(\nu=7-12x-6v/5\) throughout. Since
\(\nu>0\), the inequality
\(2\nu\sqrt{w(2+A)}\le\nu^2w+2+A\)
allows us to use a single polynomial for the chord.
In addition to \(\Delta,E\), test positivity of
\[
\begin{aligned}
 Q&=2c_*-w,\\
 P&=2\nu\big[M-D(T(w)+s_*S)\big]-D(\nu^2w+2+A),\\
 Z&=(M-D(1+\rho)f)E-D(1+\rho)A(2+A)(1+x-x^2).
\end{aligned}
\]
Use \(Q\) only for linear \(T\), and \(E,Z\) only if \(L>b\).
Then \(Q>0\) permits the linear bound and \(P>0\) controls the chord.
For that edge the inequalities \(E,Z>0\) control the weighted radial term.
Consequently \(D\max_j w_jG_j<M\), contradicting~\eqref{goal}.

\paragraph{Coefficient check.}
Set \(H=1+\gamma^2x^2\) where \((q,s)=U(\gamma x)\).
Clear denominators of \(\Delta,Q,P,E,Z\) by
\(H^2,H,H^2,1,H^2\), respectively. The factors \(1/x\)
cancel since \(A+B(0)\) and \(\rho\) have a factor \(x\).
Use the degree in each free variable, with the following exceptions.
For \(P\) on domain I with \(L\le b\), use degree nine in \(v\). For \(Z\) on domain II,
use degree eight in \(y\).
All coefficients exceed \(1/2000\) except for zeros in I when
\(L>b\). These occur on the face \(x=0\) for \(\Delta\) and on
\(x=0,y=1\) for \(Z\). Since \(x>0\), the inequalities are strict.

\section{Estimates for order seven}\label{sevenapp}
We prove Lemma~\ref{losslemma} in the notation of Section~\ref{orderseven}, bounding the
radii first and then the losses.

\subsection{The smallest radius}
\begin{lemma}\label{seven-minimum}
The smallest light radius exceeds two thirds of the mean of all four.
\end{lemma}
\begin{proof}
Suppose otherwise. Temporarily normalize the three largest radii
\(X\ge Z\ge W\) by \(X+Z+W=3\). Then \(5x_4\le3\), so \(2\mu\le B:=12/5\).
Compare \(A,1,2,3\) by Corollary~\ref{fourtri}, keeping the fourth light
direction in the balance equation. Write \(P=KB\), \(M=17/12\) and
\(f=1-f_{2K-1}\). Direct squaring gives
\[
 f(1/2)<5/16,\qquad f(1)<7/9,\qquad f(2/7)<1/7.
\]

We first show that \(X<M\). Put \(s=t_1+t_2\). For fixed \(s\), concavity of \(Q\) gives a
lower bound on the sum of the two long edges by placing all of \(s\) at one endpoint. Use
projection \(2K-1\) there and projection one at the other endpoint. Since \(f\ge0\),
\[
 \sqrt{(X-Z)^2+2XZ(3s-3/2)_+}\le P-X-Z+Xf(s).
\]
If \(X\ge M\), the right side is below \(X-Z\) for \(s\le1/2\)
by convexity and \(f(0)<5/16\). At \(s=1\) it is below \(X\) since
\(2Z\ge3-X\). Between \(1/2\) and \(1\) the left side is concave and
the right side convex, a contradiction.

Put \(T=t_1+t_2+t_3\). Subtracting the fourth row from the sum over
all pairs gives \(\sum_{1\le i<j\le3}g_{ij}=3T-1/2\).
We claim that \(T<2/7\). Subtract \(3T-1/2\) from the sum of the three bounds \(L\)
in~\eqref{convexseven}. On \(2/7\le T\le1\) the resulting convex function attains its
maximum at a vertex. Thus we need only consider \(T=2/7\) or \(T=1\) with all of \(T\)
concentrated at a single radius \(x\). Denote the other radii by \(y,z\) and put
\(H=P+hx\), with \(h=1/7,7/9\), respectively.
Use the preceding projections on the incident edges and \(p=K\)
on the opposite edge. Replacing positive-part squares by squares
and using \(K\le1\) on the opposite edge, it suffices after
multiplication by \(2xyz\) to show
\[
 (6T-1)xyz-x(B-2y)(B-2z)-(H-2x)\big(H(y+z)-4yz\big)>0 .
\]
At fixed \(x\) this is affine in \(yz\) with \(y+z=3-x\).
The extreme products occur at \(y=z\) or, up to interchange, \(y=M\).
With \(z=3-x-y\), each of the resulting four cubics in \(x\) has
negative leading coefficient, negative discriminant and positive
value at \(M\), by substitution. Each therefore has just one real
root, to the right of \(M\). This proves the claim.

Finally let \(D=X-W\). Perpendicular balance gives
\(\sum_{i=1}^3\sqrt{t_i(2-t_i)}\ge\sqrt{1-T^2}\).
Since \(\sqrt{(1-c^2)(1-4/49)}>1/9\), the left side of
\eqref{lightwire} for the comparing angles with \(n=3\) and
\(\rho=17/20\) satisfies
\[
 \sum_{i=1}^3x_i(c-f_c(t_i))
 <\frac{2X}{7}-\frac W9
 \le\frac{11+25D}{63}
 <-\frac{3c}{5}+\frac{K}{3\rho}\left(2+\frac{4D}3\right).
\]
Here \(X\le1+D\) and \(W\ge1-D\). By~\eqref{seven-distance}, the final expression bounds
the right side from below. This contradicts~\eqref{lightwire}.
\end{proof}

\subsection{The six light distances}
Restore \(\sum x_i=4\). Write \(y=x_4=1-z\), \(F=f_c\) and
\(c=1369K/1360\) as in Section~\ref{orderseven}.

\begin{lemma}\label{six-light-distances}
We have \(\sum_i s_i>3/8+(z+5\Delta)/16\).
\end{lemma}
\begin{proof}
Apply Corollary~\ref{fourtri} to the four light indices, retaining \(A\) in the balance
equation. The sum of the four unit vectors has norm three, so the six quantities
\(g_{ij}=1-e_i\cdot e_j\) sum to \(7/2\). The sum of any two vectors has norm at least one,
whence \(g_{ij}\le3/2\).

Put \(a=2K^2/9\), \(h=7/8-1/3\) and \(b=2h/(3/2-a)\). We claim
\begin{equation}\label{affine-pair7}
 d_{ij}\ge(x_i+x_j)/3+h(x_i-x_j)+by(g_{ij}-a)\qquad(i<j).
\end{equation}
Write \(t=x_j/x_i\), \(g=g_{ij}\) and \(\sigma=K^{-2}-1/9\).
By separation and pair comparison,
\[
 \frac{d_{ij}}{x_i}\ge
 \max\left\{\ell:=t/3+w,\ K^{-1}\sqrt{(1-t)^2+2tg}\right\},
 \qquad w=\sqrt{K^{-2}-\sigma t^2}.
\]
The terms agree at \(g_0=1-t+K^2\ell/3\in[a,3/2]\), using \(2/3\le\ell\le1/K+1/3\).
By monotonicity up to \(g_0\) and concavity beyond it, it suffices
to check \(g_0\) and \(3/2\), replacing \(y/x_i\) by \(t\) at both.
At \(3/2\) the right side of~\eqref{affine-pair7} after division
and replacement is \(7(1+t)/8\), below \(\sqrt{3}(1+t)/(2K)\).

At \(g_0\) the claim reduces to
\[
 A(w-1/3)\ge (1-t)B,\qquad
 A=1-bK^2t/3,\quad B=h+bt(1-K^2/9).
\]
Cauchy--Schwarz gives \(w+t/2\le K^{-1}\sqrt{1+1/(4\sigma)}<7/6\).
For \(t<1\) this yields
\[
 \frac{w-1/3}{1-t}=\frac{\sigma(1+t)}{w+1/3}>
 \frac{2\sigma(1+t)}{3-t}\ge\frac BA .
\]
Indeed \(2\sigma(1+t)A-(3-t)B\) has three positive coefficients
in the basis \((1-t)^2,t(1-t),t^2\), as direct substitution shows.
At \(t=1\) the displayed inequality at \(g_0\) is an equality.

Finally \(\sum_{i<j}(x_i-x_j)=4z+2\Delta\).
Summing~\eqref{affine-pair7} and applying~\eqref{lightwire} with \(n=4\) gives
\[
 \sum_i s_i\ge -\frac{4c}{3}
 +\frac{K}{4\rho}\big(4+h(4z+2\Delta)+b(1-z)(7/2-6a)\big)
 >\frac38+\frac{z+5\Delta}{16}
\]
by comparing coefficients.
\end{proof}

\newpage
\subsection{The largest radius and the angular losses}

Write \(z=1-y\), \(r=1+z/3\), \(H=19/18+z/4\) and \(e=H-r=1/18-z/12\).
Thus \(0\le z\le1/3\), and the first three radii have mean \(r\).
Divide the \(z\)-interval into thirds.

\begin{lemma}\label{seven-maximum}
The largest light radius satisfies \(x_1<H\).
\end{lemma}

\begin{lemma}\label{smallest-loss}
For \(0\le z\le 2/9\) we have \(s_4<5/72+z\).
\end{lemma}
\begin{lemma}\label{toploss}
For \(i\le3\) put \(d=r-x_i\). Then \(s_i\le(s+bd)_+\), where
\((s,b)\) equals \((1/18,5/3)\), \((1/54,5/3)\), \((1/54,11/5)\)
on the three successive thirds.
\end{lemma}

\begin{proof}[Proof of Lemmas~\ref{seven-maximum}--\ref{toploss}]
Choose the edge from \(A\) to the light site \(i\) under consideration. Write \(x=x_i\),
\(u=t_i\), and let \(v_j=t_j\) and \(g_j=g_{ij}\) for the other three sites.
By balance and pair comparison,
\[
 a_i\le u\le5/6,\qquad \sum v_j=1-u,\qquad
 \sum g_j=1+3u,\qquad g_j\ge3(u+v_j)-3/2.
\]

\paragraph{Two tests on a simplex.}
We will bound every \(v_j\) by \(\nu\in[(1-u)/2,1-u]\).
By convexity of \(L\) in~\eqref{convexseven}, its sum over the three
edges is then bounded by the largest sum at a permutation of
\((\nu,1-u-\nu,0)\). We also use convexity on each interval \(\nu\le v\le1-u\)
to prove the cap itself.

Use one projection rule for both tests. The arguments \(u,v\)
will be affine on the indicated intervals or rectangles.
At each corner choose
\[
 p=1-2(1-K)\frac{u}{u+v},\qquad
 A=f_p(u),\qquad B=f_{2K-p}(v),
\]
with \(p=1\) when \(u=v=0\), rounding only the radical in each \(f\) down to a multiple of
\(10^{-3}\).
Interpolate \(A,B\) linearly in each coordinate.
Concavity of \(Q\) gives \(Q(x,u)+Q(w,v)\ge2KR+xA+wB\) throughout
for any fixed radii \(x,w\). Thus, writing \(P=8K/3\), we have
\[
 L(x,w;u,v)\le V_v(x,w):=
 \frac{(P-xA-wB)^2-(x-w)^2}{2xw}.
\]
For \(0<x,w<P/2\) this decreases in each radius. For the three vertex
arguments in the displayed order, write \(A_j,B_j,V_j\).
Both coefficient lists are nondecreasing by inspection at the corners.
The expansion
\[
 2xV_j(x,w)=\frac{(P-A_jx)^2-x^2}{w}
             +2x-2B_j(P-A_jx)-w(1-B_j^2)
\]
shows by rearrangement that pairing the terms with the radii in increasing order maximizes
their sum. Transferring part of a smaller radius to a larger one can only increase this
sum. Indeed, the derivative with respect to \(w\) is negative and has larger magnitude for
the earlier term at the smaller radius. During the transfer keep the assignment fixed, even
if the two smaller radii change order.

For the choices of radii below, we therefore need two inequalities,
\[
\begin{aligned}
 E_v(x,w)&=2xw\big(3(u+v)-3/2-V_v(x,w)\big)>0
                   &&(v=\nu,1-u),\\
 J(x,Y)&=2xY_1Y_2Y_3\Big(1+3u-\sum_j V_j(x,Y_j)\Big)>0 .
\end{aligned}
\]
The first test needs only lower bounds for the two radii.
The second uses the radii after transfer and contradicts the row sum.

\paragraph{The largest radius.}
Suppose \(X=x_1\ge H\) and use this site as the center.
Since \(X\le 4-3y=1+3z\), use \(2/99\le z\le1/3\) throughout this step.
Keep the original price and balance equations. In the triangle inequalities truncate each
light radius at \(5/4\). Truncation can only decrease \(Q\), the absolute difference of two
radii and their product. Thus no image edge increases, and all radii now lie below \(P/2\).
Set \(h=(2+z)/3\). Each \(v_j<h\), since convexity and \(E_v(H,y)>0\)
exclude \(v\ge h\) by the three vertices
\((u,v)=(0,h),(0,1),(1-h,h)\).
Convexity on the remaining angular polytope leaves three profiles
up to permutation, given by
\[
 (u,\nu)=(0,h),\qquad (1-h,h),\qquad (5/6,1/6).
\]
When \(X\ge5/4\) we use \(J(5/4,(2/3,2/3,2/3))>0\), by monotonicity.
Otherwise transfer radius from the middle of the other sites to the
largest until the latter has radius \(X\). We use
\(J(X,(y,3+z-2X,X))>0\) with \(X=H+\lambda(5/4-H)\) on
\(0\le\lambda\le1\). Both cases contradict the row sum.
Hence the first three radii lie in \([r-2e,H]\).

\paragraph{The smallest radius.}
Let \(U\) interpolate the values \((4,9,15)/32\) linearly at
\(z=0,1/9,2/9\). We show that \(u\ge U\) is impossible.
Set \(h=5/6+3z/4\) and \(w=r-2e\).
For \(U\le u\le1/2\) the cap \(\nu=h-u\) follows by convexity in
\((u,u+v)\) on \([U,1/2]\times[h,1]\), using \(E_v(y,w)>0\)
at its four corners. Above \(1/2\) discard the cap.
The angular vertices depend affinely on \(u\), so convexity again
reduces the sum test to the endpoints. At \(1/2\) use the larger simplex.
After transferring radius to the upper bound \(H\) we thus need only
\(J(y,(w,H,H))>0\) at
\[
 (u,\nu)=(U,h-U),\qquad (1/2,1/2),\qquad (5/6,1/6).
\]
These tests are univariate on each of the first two thirds.
There we also have
\[
 y^2(1-c^2)U(2-U)-(cyU-5/72-z)^2>0.
\]
Thus \(y(c-F(U))<5/72+z\). Convexity of \(c-F\), together with \(F(0)=c\)
and \(0\le a_4\le u<U\), proves the second lemma.

\paragraph{The three largest radii.}
Suppose \(x(c-F(a_i))>(s+bd)_+\). By convexity,
\(x(c-F(u))>(s+bd)_+\). Put \(u_*=2(1-c^2)\), \(u_1=3/10\) and \(q=18/25\).
Rationalization gives \(u>u_*\) and
\[
 c-F(u)=\frac{u-u_*}{c+\sqrt{(1-c^2)(2/u-1)}}.
\]
For \(u\le u_1\) the arithmetic--geometric mean inequality gives
\[
 u-u_*+b\big(c+\sqrt{(1-c^2)(2/u-1)}\big)
 \ge bc-u_*+3\sqrt[3]{b^2(1-c^2)(2-u_1)/4}
 > (b+s)/q,
\]
the last step by cubing for each of the three pairs. Since \(r\ge1\),
solving the failed inequality for \(d\) gives
\[
 d\le D:=\frac{qr(u-u_*)-s}{b}.
\]
Indeed, writing \(l=c+\sqrt{(1-c^2)(2/u-1)}\), the required inequality after clearing the
positive denominator is \(b+s/r\le q(u-u_*+bl)\). For \(u\ge u_1\) use \(D=2e\).

In each third with right endpoint \(Z\) put \(h=\min(u_1,5/12-Z/2)\).
Use
\[
 \nu=\frac23+\frac{2z-u}{5}\quad(u_*\le u\le h),
 \qquad \nu=1-u\quad(h\le u\le u_1).
\]
Omit the second range when it has zero length. The cap lies between \((1-u)/2\) and \(1-u\)
by checking the corners. On each lower rectangle it follows from \(E_v(r-D,y)>0\).
For \(u_1\le u\le5/6\) take \(\nu=1-u\) on the full \(z\)-interval.
Transferring radius from the middle to the largest of the other
sites gives \(Y=(y,r+d-e,H)\), even if its middle entry ends below \(y\).

It remains to justify using \(d=D\) in the sum test.
Put \(x=r-d\), \(w=r+d-e\), \(t=x/w\) and \(a=A_2\). Differentiate the
expansion above, using \(A_1\le a\). Replacing each \(B_j\) by one
decreases the derivative since \(x+w<P\). Thus
\[
\begin{aligned}
 2x^2\partial_d\sum_j V_j(x,Y_j)
 &\ge P(P/y+P/H-4)+(t-1)\frac{P(2x+2w-P)}w\\
 &\quad-t^2(1-a)\big(2P-(1+a)(x+w+w^2/y)\big)\\
 &>2-6(1-t)_+-t^2>0 .
\end{aligned}
\]
Indeed \(-e\le d\le D\le1/8\) by checking corners. Hence
\(w\ge7/8\) and \(19/10\le x+w\le11/5\). Also \(4/5\le t\le5/4\) since \(r+4e=11/9\ge9D\)
and \(r\ge14e\).
Use \(H\le7/6\), \(y\le1\) and \(a\ge3/8\), the last inequality
again checked at the corners.
The last concave bound is positive at both endpoints.
Consequently \(J(r-D,(y,r+D-e,H))>0\) suffices.

\paragraph{Coefficient check.}
The tests for \(E_v\), \(J\) and the squared loss bound have least Bernstein coefficient
greater than \(1/4000\), using affine unit coordinates on the stated
intervals or rectangles and the corner rule above.
For the largest radius the degrees in \((\lambda,z)\) are at most
\((4,6)\) and for the smallest the degree is at most six.
For the last lemma, \(E_\nu,E_{1-u}\) have bidegrees \((4,4),(4,2)\)
in \((u,z)\). For \(J\) the bidegree is \((5,6)\) on the capped
rectangles, \((5,4)\) on the uncapped parts below \(u_1\),
and \((2,4)\) above. This proves the three lemmas.
\end{proof}

\subsection{Combining the estimates}\label{seventable}
Use \(\eta=s\) and \(b\) from Lemma~\ref{toploss}.
Since \(x_1-r\le e=1/18-z/12\), take \(E=1/18\) throughout.
On the first two thirds Lemmas~\ref{six-light-distances}
and~\ref{smallest-loss} give
\begin{equation}\label{global7}
 S>\frac{11}{36}-\frac{15}{16}z+\frac5{16}\Delta .
\end{equation}
The ratio of any smaller to any larger radius
among the first three is at least \((r-2E)/(r+E)\ge5/6\).
For \(5/6\le t\le1\), concavity and the endpoints give
\[
 \sqrt{(1-t^2)/K^2+t^2/9}\ge1/3+7(1-t)/4 .
\]
Hence~\eqref{seven-distance} and~\eqref{lightwire} with \(n=3\) imply
\begin{equation}\label{local7}
 S\ge -c(1-z)+\frac{K}{3\rho}\left(2r+\frac72\Delta\right)
 >-\frac29+\frac54z+\frac43\Delta .
\end{equation}
On the middle third, average~\eqref{global7} and~\eqref{local7}
with weights \(4,3\) to cancel \(z\). Thus on the successive thirds
\(S\) strictly exceeds, respectively,
\[
 \frac15+\frac\Delta4,\qquad
 \frac5{63}+\frac{3\Delta}4,\qquad
 \frac1{18}+\frac{4\Delta}3.
\]
These dominate \(3\eta+\tfrac23(b-\eta/E)\Delta\), which on the same
thirds equals
\[
 \frac16+\frac{4\Delta}9,\qquad
 \frac1{18}+\frac{8\Delta}9,\qquad
 \frac1{18}+\frac{56\Delta}{45},
\]
since \(0\le\Delta\le3E\). This proves Lemma~\ref{losslemma}.

\newpage
\section{Comparison on graph blocks}\label{blocks}
Join each row to the columns allowed in that row. The \emph{blocks} of this bipartite graph
are its maximal connected subgraphs without a cut vertex, including bridges and isolated vertices.

\begin{theorem}[Block decomposition]\label{blockthm}
Row comparison holds for a pattern exactly when it holds on every block. It suffices that
each block have at most four vertices on one side, which may vary by block. One may first
group tests on a common triple as in Theorem~\ref{balance4}.
\end{theorem}
\begin{proof}
Padding with zeros gives necessity. For sufficiency, we need only treat disjoint unions and
gluing at one vertex. By Lemma~\ref{transpose} the shared vertex may be taken to be a column.

Fix a stationary list on the union. On each part consider realizations of the prescribed
lengths that pass its tests, temporarily omitting balance. Their Gram matrices form a
compact convex set. For any \(c\ge0\), the construction in~\eqref{touch} gives a weighted
sum of length \(L_y(c)\) on the sublist \(y\). Placing all images on a ray gives the sum of
the weighted lengths and passes all tests.

For disjoint parts \(A,B\), the intervals of possible lengths of their sums intersect,
since stationarity gives \(L_{y_A}(\mathbf{1})\le\sum_{j\in B}|y_j|\) and conversely.
Choose sums of equal length and rotate them to be opposite. This also handles a shared zero
vector by deleting it.

Otherwise, rescale the shared vector \(u\) to unit length and write \(e\) for its image.
Let \(A,B\) denote the unshared columns on either side and \(a,b\) their image sums. We
need \(a=-e-b\). Put \(P(v)=(e\cdot v,|v|^2)\). The possible values of \(P(a)\) and
\(P(-e-b)\) form compact convex sets, being linear images of the respective sets of Gram
matrices. If they intersect, we can align the vectors by an orthogonal transformation
fixing \(e\), enlarging the space if needed.

To exclude strict separation it suffices to prove for every real \(t\)
\begin{equation}\label{glue}
 \min_A |a+t e|\ \le\ \max_B |b+(1-t)e|
\end{equation}
and the same with the parts exchanged. Squaring tests the functionals \((2t,1)\).
Exchanging parts and replacing \(t\) by \(1-t\) gives the reverse comparison. Limits cover
the first coordinate alone.

For \(t<0\), take \(|a|=L_{y_A}(\mathbf{1})\le1+\sum_{j\in B}|y_j|\) and put all images of
\(B\) on the ray of \(e\). For \(t\ge0\), by~\eqref{touch} the left side of~\eqref{glue} is
at most the cone maximum for weights one on \(A\) and \(t\) at \(u\).
Fix a unit direction \(w\). Map the cone radially to a Euclidean half-plane, preserving
lengths and sending \(v\) to polar angle \(\angle(v,w)\) from a fixed unit vector \(w'\).
The angular triangle inequality makes this map \(\Phi\) nonexpansive. Applying \(\Phi\) to
the test vector as well verifies all tests. Also \(\Phi(x)\cdot w'=[x,w]\).
Taking \(e=\Phi(u)\) and \(b=\sum_{j\in B}\Phi(y_j)\), stationarity gives
\[
 \sum_{j\in A}[y_j,w]+t[u,w]
 \le(t-1)[u,w]-\sum_{j\in B}[y_j,w]
 =((t-1)e-b)\cdot w'\le |b+(1-t)e| .
\]
Taking the supremum over \(w\) and then the positive part proves~\eqref{glue}.
\end{proof}

\end{document}